\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{HTML}{10394C}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{bookmarksnumbered=true,pdfauthor={EntropyOutOfEntropy},pdftitle={Products of two commutators over division rings}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3ex}{1.3ex}{\large\bfseries\color{ink}}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newcounter{mainresult}
\renewcommand{\themainresult}{\Alph{mainresult}}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\F}{\mathbb F}
\newcommand{\byline}{EntropyOutOfEntropy}
\usepackage{tikz,listings}
\definecolor{bluezero}{HTML}{14618F}
\definecolor{redone}{HTML}{B34019}
\definecolor{greent}{HTML}{00765E}
\tikzset{graph/.style={draw=ink,line width=.85pt},
 dot/.style={circle,inner sep=0pt,minimum size=16pt,font=\small\bfseries,text=white},
 zero/.style={dot,fill=bluezero},one/.style={dot,fill=redone},third/.style={dot,fill=greent},
 special/.style={draw=redone,dashed,line width=1.2pt}}
\newcommand{\keycolors}{\textcolor{bluezero}{\textbf{Blue} $=0$}\qquad
\textcolor{redone}{\textbf{Orange} $=1$}\qquad
\textcolor{greent}{\textbf{Green} $=t$}}
\newcommand{\fanpicture}[2]{%
\begin{tikzpicture}[graph]
\node[third] (h) at ({(#1-1)*#2/2},1.42) {\the\numexpr#1+1\relax};
\foreach \i in {1,...,#1}{
\ifodd\i \node[zero] (n\i) at ({(\i-1)*#2},0) {\i};
\else \node[one] (n\i) at ({(\i-1)*#2},0) {\i};\fi
\draw (h)--(n\i);
\ifnum\i>1 \pgfmathtruncatemacro{\prev}{\i-1}\draw (n\prev)--(n\i);\fi}
\end{tikzpicture}}
\newcommand{\exlink}[2]{\hyperref[#1]{\textcolor{greent}{#2}}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Products of two commutators\\[2pt] over division rings\par}
\medskip{\large\byline\par}
\href{mailto:maradona20200204@gmail.com}{\texttt{maradona20200204@gmail.com}}\par
\smallskip January 5, 2027
\end{center}
\begin{abstract}
We answer Question 4.6 of Bre\v sar, Gardella and Thiel by removing the infinite-center hypothesis from their factorization theorem. We construct two factors whose support graphs admit three colors. Only two of the three labels need to be central, so the argument works even when the center has two elements. A matrix label for a repeated color gives a separate proof of Botha's field theorem, including the two-element field. Lean~4 verifies Theorem~\ref{main}. Python illustrates the constructions.
\end{abstract}

\medskip
\refstepcounter{mainresult}\label{main}
\pdfbookmark[1]{Theorem A}{mainbox}
\noindent\begingroup%
\setlength{\fboxsep}{10pt}\setlength{\fboxrule}{.85pt}%
\fcolorbox{ink}{ink!3}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
{\color{ink}\large\bfseries Theorem \themainresult}\hfill
{\small\color{ink}Answer to \cite[Question 4.6]{BGT}}\par\smallskip
Let $D$ be \emph{any division ring} and let $n\ge 2$. Every $A\in M_n(D)$ is a product of two additive commutators. More precisely, there exist $X,Y,Z,W\in M_n(D)$ such that
{\large\color{ink}
\[
  A=[X,Y][Z,W]=(XY-YX)(ZW-WZ).
\]}
\vspace{-1.4ex}
\end{minipage}}\endgroup\par

\section{How the proof fits together}
\noindent Botha proved the field case for every $n\ge 2$, including over $\mathbb F_2$ \cite[Theorem~4.1]{Botha}. Bre\v sar, Gardella and Thiel treated singular matrices over division rings \cite[Proposition~4.7]{BGT}. For an invertible matrix over a noncommutative division ring, we pass to companion blocks and choose a factorization for each block or group of blocks.

\begin{center}
\newcommand{\maplink}[4]{\hyperref[#1]{\parbox[c][9.8mm][c]{31mm}{\centering
  {\sffamily\small\bfseries\color{#2}#3}\\[1pt]%
  {\footnotesize\color{ink}#4}}}}
\begin{tikzpicture}[
 box/.style={draw=bluezero!65,fill=bluezero!4,rounded corners=3pt,line width=.55pt,inner sep=0pt},
 prior/.style={box,draw=ink!55,fill=ink!3,dash pattern=on 2pt off 1.4pt},
 edge/.style={->,>=stealth,draw=ink!80,line width=.58pt,shorten >=1.2pt,shorten <=1pt},
 guide/.style={draw=greent!80,thin,densely dotted},
 sample/.style={align=center,font=\footnotesize,inner sep=1pt,text=greent}]
\node[box] (color) at (0,1.87) {\maplink{color}{bluezero}{Three colors}{Lemma~\ref*{color}}};
\node[prior] (two) at (0,-1.12) {\maplink{ordertwo}{ink}{Order two}{BGT, Prop.~4.2}};
\node[box] (large) at (4,3.39) {\maplink{large}{bluezero}{Large blocks}{Lemma~\ref*{large}}};
\node[box] (extra) at (4,1.67) {\maplink{extra}{bluezero}{Mixed blocks}{Lemma~\ref*{extra}}};
\node[sample] (exfig) at (0,3.39) {\exlink{five}{Example \ref*{five}}\\[1pt]\exlink{six}{Example \ref*{six}}};
\node[sample] (exlarge) at (4,2.54) {\exlink{case1}{Cases 1--3}, \exlink{case4}{4--6}, \exlink{case10}{10}, \exlink{case11}{11}};
\node[sample] (exextra) at (4,.87) {\exlink{case7}{Cases 7--9} and \exlink{case12}{12}};
\node[sample] (excolor) at (0,.72) {\exlink{worked}{Case 10 in full}\\\exlink{worked}{Section \ref*{worked}}};
\draw[guide] (exfig.east)--(large.west);
\draw[guide] (large.south)--(exlarge.north);
\draw[guide] (extra.south)--(exextra.north);
\draw[guide] (color.south)--(excolor.north);
\node[box] (three) at (4,.14) {\maplink{three}{bluezero}{Order three}{Lemma~\ref*{three}}};
\node[box] (cyclic) at (4,-1.18) {\maplink{cyclic}{bluezero}{Cyclic blocks}{Lemma~\ref*{cyclic}}};
\node[box,fill=greent!6,draw=greent!75] (join) at (8,.77) {\maplink{assemble}{greent}{Group blocks}{Proof on p.~\pageref*{assemble}}};
\node[prior] (field) at (8,3.39) {\maplink{bothathm}{ink}{Botha's theorem}{Theorem~\ref*{bothathm}}};
\node[prior] (sing) at (8,-1.18) {\href{https://arxiv.org/pdf/2404.18116\#page=10}{\parbox[c][9.8mm][c]{31mm}{\centering{\sffamily\small\bfseries\color{ink}Singular matrices}\\[1pt]{\footnotesize BGT, Prop.~4.7}}}};
\node[box,fill=ink,draw=ink] (main) at (12,.77)
 {\hyperref[main]{\parbox[c][13mm][c]{31mm}{\centering\color{white}
 {\sffamily\bfseries Theorem \ref*{main}}\\[2pt]{\small $A=[X,Y][Z,W]$}}}};
\node[sample] (lean) at (12,-.55) {\exlink{leanproof}{Lean verification}\\\exlink{leanproof}{Section~\ref*{leanproof}}};
\draw[guide] (main.south)--(lean.north);
\foreach \t in {large,extra,three}{\draw[edge] (color.east)--(\t.west);}
\draw[edge] (two.east)--(three.west);
\draw[edge] (large.east)--(join.north west);
\draw[edge] (extra.east)--([yshift=5pt]join.west);
\draw[edge] (three.east)--([yshift=-2pt]join.west);
\draw[edge] (cyclic.east)--([yshift=-9pt]join.west);
\draw[edge,rounded corners=2pt] (two.south)--++(0,-.38) -| (6.19,-.54) -- (join.south west);
\draw[edge] (field.east)--(main.north west);
\draw[edge] (sing.east)--(main.south west);
\draw[edge] (join.east)--(main.west);
\end{tikzpicture}\par
\smallskip
{\footnotesize Select a box to open its statement or proof. Dashed boxes mark earlier results.
\textcolor{greent}{Green links open examples or Lean.}}
\end{center}

\noindent\hyperref[motive]{\textbf{Why three colors suffice (p.~\pageref*{motive}).}}
For $H=\diag(h_1,\ldots,h_n)$, writing a zero-diagonal matrix $M$ as $[H,K]$ requires
\[
 h_i k_{ij}-k_{ij}h_j=m_{ij}.
\]
Where $m_{ij}\ne0$, a proper coloring gives distinct labels from $0,1,t$. At least one is central. Thus the equation reduces to multiplication by $h_i-h_j$ on one side, and this difference is invertible.

\par\smallskip\noindent{\footnotesize
\hyperref[notation]{Notation}\hfill\hyperref[tut]{Quick Tutorial}\hfill
\hyperref[review]{Review of BGT}\hfill\hyperref[bothasec]{Botha's theorem}\hfill
\hyperref[leanproof]{Lean verification}\hfill\hyperref[ai]{AI Declaration}}\par
\newpage
\subsection{Notation}\label{notation}
Matrices act on column vectors from the left. Scalars act on the right. In particular, $A(e_i b)=(Ae_i)b$ for $b\in D$. Indices start at $1$ in the paper and at $0$ in the Python listing.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.26}
\noindent\begin{tabular}{@{}p{.251\linewidth}@{\hspace{.025\linewidth}}p{.724\linewidth}@{}}
\hline
\textbf{Symbol} & \textbf{Meaning}\\
\hline
\multicolumn{2}{@{}l}{\color{ink}\bfseries Rings and matrices}\\
$D,\ Z(D)$ & A division ring and its center.\\
$\mathbb F_2,\ \mathbb Q$ & The field with two elements and the field of rational numbers.\\
$n,\ m$ & Order of the input matrix and order of a companion block.\\
$D^n,\ e_i$ & The right vector space of columns and its $i$th standard basis vector.\\
$M_n(D),\ GL_n(D)$ & All $n$-by-$n$ matrices over $D$ and their group of units.\\
$I_n,\ \diag(\cdots)$ & Identity matrix and diagonal or block diagonal matrix.\\
$E_{ij},\ \operatorname{ad}_H$ & Matrix unit in position $(i,j)$ and the map $K\mapsto[H,K]$.\\
$[X,Y]$ & Additive commutator $XY-YX$. The order of the factors matters.\\
$A\sim B,\ A\oplus B$ & Similarity ($B=S^{-1}AS$ for some invertible $S$), and block direct sum.\\
\hline
\multicolumn{2}{@{}l}{\color{ink}\bfseries Companion blocks and support graphs}\\
$C_m(b_1,\ldots,b_m)$ & Companion matrix with columns $e_2,\ldots,e_m,\sum_j e_j b_j$.\\
$P,\ Q$ & The factors of $C_m$ or $C_m\oplus(d)$, in that order.\\
$c=b_2b_1^{-1}$ & Correction in entry $(2,m-1)$ of $P$ in Lemma~\ref{large}. It satisfies $cb_1=b_2$.\\
$(d)$ & The one-by-one block with entry $d$ in Lemma~\ref{extra}.\\
$M=(m_{ij}),\ G(M)$ & A matrix and its undirected support graph. Distinct vertices $i,j$ are adjacent if $m_{ij}\ne0$ or $m_{ji}\ne0$.\\
$0,1,t$ & Three labels with $t\in D\setminus\{0,1\}$. Only $0$ and $1$ must be central.\\
$h_i,\ H,\ K$ & Color of vertex $i$, diagonal matrix $H=\diag(h_1,\ldots,h_n)$, and the solution $K=(k_{ij})$ of $[H,K]=M$.\\
$H_P,K_P,H_Q,K_Q$ & Matrices obtained by applying Lemma~\ref{color} separately to $P$ and $Q$.\\
$r,s,u$ & Sizes of the three color classes in the block form of a zero-diagonal matrix.\\
$X,Y,V,W$ & In Lemma~\ref{three}, $X$ is the lower right block, $X=Y[V,W]$, $Y$ is an invertible commutator and $V$ is invertible.\\
\hline
\multicolumn{2}{@{}l}{\color{ink}\bfseries Cyclic decomposition and examples}\\
$R=D[z],\ V$ & Polynomial ring in a central variable and the space $D^n$ with right action $v\cdot z=Av$ in Lemma~\ref{cyclic}.\\
$B,\ \Phi$ & Presentation matrix $B=zI_n-A$ and map $\Phi(\sum_k v_kz^k)=\sum_k A^kv_k$ with kernel $BR^n$.\\
$U,W,\ p_i$ & Invertible polynomial matrices and diagonal entries in $UBW=\diag(p_1,\ldots,p_n)$.\\
$pR,\ R/pR$ & Principal right ideal and quotient right module. The ideal need not be two-sided.\\
$q,r$ & Local quotient and remainder in $a=qp+r$ for row elimination or $a=pq+r$ for column elimination.\\
$\overline{f}$ & Class of the polynomial $f$ modulo $pR$.\\
$i,j,k$ & In quaternion coefficients these are the units with $i^2=j^2=k^2=ijk=-1$. Elsewhere they denote indices.\\
$a=(1+i)/2$ & Quaternion used in the matrix $W$ of Case 10.\\
\hline
\end{tabular}
\endgroup

\medskip
\noindent\textit{Local notation.} In Lemma~\ref{three}, $b,c$ denote the off-diagonal blocks and $d$ is a nonzero commutator in $D$. In Section~\ref{worked}, $X,Y,Z,W$ are the four arguments of Theorem~\ref{main}.
\newpage
\subsection{Motivation: why does coloring enter the proof?}
\label{motive}
Let $M=(m_{ij})$ have zero diagonal. We seek $M=[H,K]$ with $H=\diag(h_1,\ldots,h_n)$. How often can we reuse a diagonal entry of $H$? Over a field the answer depends only on the positions of the nonzero entries of $M$. Indeed,
\[
 [H,K]_{ij}=h_i k_{ij}-k_{ij}h_j=(h_i-h_j)k_{ij}.
\]
Equal labels force the output entry to vanish. Conversely, whenever $m_{ij}\ne0$ and $h_i\ne h_j$, we can set $k_{ij}=m_{ij}/(h_i-h_j)$. Set all other entries of $K$ to zero. Thus a choice of labels works exactly when
\[
 m_{ij}\ne0\quad\Longrightarrow\quad h_i\ne h_j.
\]
Join $i$ to $j$ if either $m_{ij}$ or $m_{ji}$ is nonzero. The condition says precisely that the labels give a proper vertex coloring of $G(M)$.

\medskip\noindent\textbf{A path on four vertices.}
Consider the matrix below with $a,b,c,d,e$ nonzero. The two entries $a,b$ give a single edge, while $c$ alone gives the middle edge.
\begin{center}
\begin{minipage}{.43\linewidth}\centering
$M=\begin{pmatrix}
0&a&0&0\\ b&0&c&0\\ 0&0&0&d\\ 0&0&e&0
\end{pmatrix}$
\end{minipage}\hfill
\begin{minipage}{.55\linewidth}\centering
\begin{tikzpicture}[graph]
\node[zero] (a) at (0,0) {1};
\node[one] (b) at (2,0) {2};
\node[zero] (c) at (4,0) {3};
\node[one] (d) at (6,0) {4};
\draw (a)--node[above] {$a,b$} (b);
\draw (b)--node[above] {$c$} (c);
\draw (c)--node[above] {$d,e$} (d);
\foreach \v/\h in {a/0,b/1,c/0,d/1}
  \node[below=8pt] at (\v.center) {$\h$};
\end{tikzpicture}\\
{\small Vertex indices inside, diagonal labels below.}
\end{minipage}
\end{center}
Alternating $0$ and $1$ gives an explicit solution over \emph{any} division ring:
\[
 H=\diag(0,1,0,1),\qquad
 K=\begin{pmatrix}
 0&-a&0&0\\ b&0&c&0\\ 0&0&0&-d\\ 0&0&e&0
 \end{pmatrix},\qquad [H,K]=M.
\]

\noindent\textbf{The linear operator behind the coloring.}
Over a field, the matrix units $E_{ij}$ form an eigenbasis for the linear map $\operatorname{ad}_H:K\mapsto[H,K]$, since
\[
 \operatorname{ad}_H(E_{ij})=(h_i-h_j)E_{ij}.
\]
A proper coloring makes the eigenvalue nonzero in every direction required by $M$. Directions outside its support may have eigenvalue zero.

\medskip\noindent\textbf{Why the third color works.}
Over a noncommutative division ring, $h_i x-xh_j$ generally cannot be factored on either side. Choose $0,1,t$ with $t\ne0,1$. Every edge then has a central endpoint. If $h_j$ is central we obtain $(h_i-h_j)x$, and if $h_i$ is central we obtain $x(h_i-h_j)$. Lemma~\ref{color} inverts these two maps explicitly.

A fourth label can introduce an edge with two noncentral endpoints. For instance, over the quaternions the map $x\mapsto ix-xj$ kills $i+j$ and hence is not surjective by finite dimensionality over the center. This explains our choice of factors in Lemma~\ref{large}: we arrange the nonzero entries of $P$ and $Q$ so that each support graph admits three colors, independently of the order of the companion block.

\newpage
\subsection{Quick Tutorial}\label{tut}
\noindent\textbf{For the construction alone, read Lemma~\ref{large}, Figure 2 and Lemma~\ref{color}, in that order.} These give the factors, their colorings and the four matrices in the final answer. Start with an invertible companion block of order $m\ge4$ over a division ring with at least three elements.

\medskip\noindent\textbf{1. Split the matrix \textnormal{(p.~\pageref{large}).}}
Read the columns of $P,Q$ in Lemma~\ref{large}. Compute $c=b_2b_1^{-1}$ first. The second coordinate of $PQe_m$ is $cb_1=(b_2b_1^{-1})b_1=b_2$, which fixes the order of multiplication.

\medskip\noindent\textbf{2. Color the factors independently \textnormal{(p.~\pageref{six}).}}
In \hyperref[six]{Figure 2}, follow the dashed edge in $G(P)$ and the spokes in $G(Q)$. For $P$, delete vertices of degree at most two, then color in reverse order. For $Q$, alternate $0,1$ along the path and use $t$ at the hub. The same index can receive different colors in the two graphs.

\medskip\noindent\textbf{3. Recover the four arguments \textnormal{(p.~\pageref{color}).}}
For each $M=P,Q$, read the colors in numerical order to form $H_M$. Use the two cases in Lemma~\ref{color} to fill $K_M$. The output is
\[
                 C_m=[H_P,K_P][H_Q,K_Q].
\]
See \hyperref[worked]{Section~\ref*{worked}, p.~\pageref*{worked}}. Run \texttt{python bgt\_examples.py --case 10} to print all four matrices.

\medskip\noindent\textbf{Other inputs.}
For $C_m\oplus(d)$ with $m\ge3$, replace Step 1 by Lemma~\ref{extra} and use the path order given there. For order three use Lemma~\ref{three}. For an arbitrary invertible input, read Lemma~\ref{cyclic} and the proof of Theorem~\ref{main} before choosing the blocks.

\medskip\noindent\textbf{For the field case, including $\F_2$.}
Section~\ref{bothasec} gives a separate proof. Start with Lemma~\ref{blockcolor}
and the four-by-four calculation that follows it. Lemma~\ref{bothasmall}
handles the small blocks without a third scalar.

\subsection{The graph-theoretic contribution}
A proper coloring partitions the index set into independent sets. For a zero-diagonal matrix this means that, after the same reordering of rows and columns, the three principal blocks vanish:
\[
 M\sim\begin{pmatrix}0&*&*\\ *&0&*\\ *&*&0\end{pmatrix},
 \qquad H=\diag(0I_r,I_s,tI_u).
\]
Here $r,s,u$ are the color class sizes. All entries in a rectangular off-diagonal block use the same left or right inverse. This explains why the number of colors matters even when the blocks are large.

The constructive step is to choose $P,Q$ together so that both admit such a partition. A shift by two puts almost all coefficients in one column of $Q$. Correcting one entry of $P$ clears the last diagonal entry of $Q$ at the cost of at most one extra edge in $G(P)$. Both graphs are then 2-degenerate, meaning every nonempty subgraph has a vertex of degree at most two. The six-dimensional example shows why two colors would fail for these particular factors.

\newpage
\subsection{Review of Bre\v sar, Gardella and Thiel}\label{review}
Matej Bre\v sar, Eusebio Gardella and Hannes Thiel ask how far multiplication enlarges the set of additive commutators in a matrix ring \cite{BGT}. Two distinctions organize their results. One can bound the length of a single product, or allow addition of several products. One can also require all brackets to share a fixed argument. These choices lead to different obstructions.

\medskip\noindent\textbf{The coefficient ring matters.}
Section 2 of \cite{BGT} exhibits a commutative unital ring with a matrix of order two outside every finite product of commutators. At the other extreme, their Theorem 3.3 gives two factors for triangular matrices of order at least three over any unital algebra over an infinite field. Under Bass stable rank one, their Theorems 3.7 and 3.9 give three factors for invertible matrices and, with the right K-Hermite hypothesis, for all matrices in these orders. The triangular result thus serves as a step toward a uniform bound for more general inputs.

\medskip\noindent\textbf{Where the infinite center enters.}
For division rings, Theorem 4.4 of \cite{BGT} obtains two factors in every order $n\ge2$. Its induction carries extra information. In a representation $Y[V,W]$, both $Y$ and $V$ are invertible and $Y$ is a commutator. Extending the block requires a nonzero $\lambda\in Z(D)$ such that $V-\lambda I$ is invertible. The spectral argument excludes only finitely many central scalars. An infinite center guarantees a remaining choice. A finite center may leave none by this counting argument.

This identifies the precise difficulty in Question 4.6. In order three we can take $\lambda=0$ because the order-two input already supplies invertible $V$. The enlarged matrix $\diag(0,V)$ is singular, so this step loses the extra information used in the induction. For higher orders we pass to cyclic blocks and construct the two support graphs directly. The conclusion concerns the two commutators alone.

\medskip\noindent\textbf{What is retained.}
We use Proposition 4.2 of \cite{BGT} for order two and Proposition 4.7 for singular matrices. The fixed-argument problem in their Section 5 has a different quantifier: over a field, their Theorem 5.4 characterizes when sums of products of $[a,x]$ exhaust the matrix ring by the condition $\deg m_a>2$ on the minimal polynomial. Our diagonal arguments vary with the factors and the input.

\medskip\noindent\textbf{Graph-theoretic context.}
Gubarev studies paths and crossings in a tree \cite[Sections 4--6]{Gubarev}. Sidki uses recursive matrices to represent automorphisms of the binary tree \cite[Example 1]{Sidki}. Both papers inspired the idea of looking for a graph-theoretic approach to Question 4.6. \emph{The proof uses neither paper's construction.} Here the graph records which pairs of indices must receive distinct diagonal entries. The graph forgets the direction of an entry for coloring purposes, while the commutator equation retains it when choosing the side of multiplication.

\newpage
\section{Three colors and the case of order three}
For $M=(m_{ij})$ let $G(M)$ be the simple graph on the indices of $M$ in which distinct vertices $i,j$ are adjacent if $m_{ij}\ne0$ or $m_{ji}\ne0$. Throughout, matrices act on columns and scalars act on the right.

\begin{lemma}[Three colors]\label{color}
Suppose $|D|\ge3$. If $M$ has zero diagonal and $G(M)$ is three-colorable, then $M$ is a commutator in $M_n(D)$.
\end{lemma}
\begin{proof}
Choose $t\in D\setminus\{0,1\}$ and a proper coloring $i\mapsto h_i$ with colors $0,1,t$. Put $H=\diag(h_1,\ldots,h_n)$. For equal colors set $k_{ij}=0$, as then $m_{ij}=0$. For distinct colors put
\[
 k_{ij}=
 \begin{cases}
 (h_i-h_j)^{-1}m_{ij},&h_j\in\{0,1\},\\
 m_{ij}(h_i-h_j)^{-1},&h_j=t.
 \end{cases}
\]
In the first case $h_j$ is central, so the required equation reads $(h_i-h_j)k_{ij}=m_{ij}$. In the second case $h_i$ is central and the equation reads $k_{ij}(h_i-h_j)=m_{ij}$. Thus $[H,K]=M$.
\end{proof}

\phantomsection\label{ordertwo}From now on assume $D$ is noncommutative. We use the following precise form of the order-two result \cite[Proposition 4.2]{BGT}. Each $X\in M_2(D)$ can be written
\[
                   X=Y[V,W],
\]
where $Y$ is an invertible commutator and $V$ is invertible. The two inverses will enter different blocks of the next calculation.

\begin{lemma}[Order three]\label{three}
Every $A\in M_3(D)$ is a product of two commutators.
\end{lemma}
\begin{proof}
If $A=\lambda I_3$ with $\lambda\in Z(D)$, let $R$ represent a three-cycle. Both factors in $A=R(\lambda R^{-1})$ satisfy Lemma~\ref{color}.

Otherwise some $v,Av$ are right linearly independent. Indeed, if every right line were invariant, we would have $Ae_i=e_i a_i$. Invariance of the lines through $e_i+e_j$ forces all $a_i$ to equal a single $a$. The line through $e_1s+e_2$ then gives $as=sa$ for every $s\in D$, contrary to our assumption.

Complete $v,Av$ to a basis. In this basis write $A=\left(\begin{smallmatrix}0&b\\c&X\end{smallmatrix}\right)$ and choose $Y,V,W$ as above. Take a nonzero commutator $d$ in $D$, which exists by noncommutativity. Then
\[
 A=\diag(d,Y)
 \left[
 \begin{pmatrix}0&0\\0&V\end{pmatrix},
 \begin{pmatrix}0&-d^{-1}bV^{-1}\\ V^{-1}Y^{-1}c&W\end{pmatrix}
 \right].
\]
The bracket has off-diagonal blocks $d^{-1}b$ and $Y^{-1}c$, and lower right block $[V,W]$. The first factor is a direct sum of commutators, hence a commutator. Conjugating all four arguments returns the factorization in the original basis.
\end{proof}

\newpage
\begingroup\small\section{Factoring a companion matrix}
Write $C=C_m(b_1,\ldots,b_m)$ for the matrix given by
\[
 Ce_i=e_{i+1}\quad(1\le i<m),\qquad Ce_m=\sum_{j=1}^m e_jb_j.
\]
Its first $m-1$ columns span the last $m-1$ coordinate lines, so $C$ is invertible precisely when $b_1\ne0$.

\begin{lemma}[A modified permutation]\label{large}
If $m\ge4$ and $b_1\ne0$, then $C=PQ$ with both factors satisfying Lemma~\ref{color}.
\end{lemma}
\begin{proof}
Start with the permutation shifting indices forward by two modulo $m$. Its inverse takes $e_2$ to $e_m$, so the coefficient $b_2$ would appear on the diagonal of the second factor. To cancel it, put $c=b_2b_1^{-1}$ and define
\[
\begin{aligned}
 Pe_i&=e_{i+2} &&(1\le i\le m-2),\\
 Pe_{m-1}&=e_1+e_2c,\\
 Pe_m&=e_2,
\end{aligned}
\qquad
\begin{aligned}
 Qe_1&=e_m,\\
 Qe_i&=e_{i-1} &&(2\le i<m),\\
 Qe_m&=\sum_{i=1}^{m-2}e_i b_{i+2}+e_{m-1}b_1.
\end{aligned}
\]
For $i<m$ we have $PQe_i=e_{i+1}$. In the last column we obtain
\[
 PQe_m=\sum_{i=1}^{m-2}e_{i+2}b_{i+2}+(e_1+e_2c)b_1=Ce_m
\]
since $cb_1=b_2$. The correction in position $(2,m-1)$ lies off the diagonal for $m\ge4$, and $Q$ also has zero diagonal.

The graph of the permutation has maximum degree at most two. Adding the edge $\{2,m-1\}$ leaves at most two vertices of degree greater than two. Every nonempty subgraph therefore has a vertex of degree at most two, since a simple graph on at most two vertices has maximum degree at most one. Delete such vertices successively and color them in reverse order. At most two colors are forbidden at each step.

Deleting vertex $m$ from $G(Q)$ leaves the path $1,2,\ldots,m-1$. Alternate two colors along this path and give $m$ the third color.
\end{proof}

\begin{example}[Order five]\label{five}
The two factors are
\[
 P=\begin{pmatrix}
0&0&0&1&0\\0&0&0&c&1\\1&0&0&0&0\\0&1&0&0&0\\0&0&1&0&0
\end{pmatrix},\qquad
 Q=\begin{pmatrix}
0&1&0&0&b_3\\0&0&1&0&b_4\\0&0&0&1&b_5\\0&0&0&0&b_1\\1&0&0&0&0
\end{pmatrix}.
\]
The second entry of the last column of $PQ$ is $cb_1$. Taking $c=b_1^{-1}b_2$ instead would give $b_1^{-1}b_2b_1$, which need not equal $b_2$.
\end{example}
\begin{center}
\keycolors\par\medskip
\begin{minipage}[b]{.46\linewidth}\centering
\begin{tikzpicture}[graph]
\node[zero] (a) at (0,0) {1};
\node[one] (b) at (1,1.12) {3};
\node[zero] (c) at (3,1.12) {5};
\node[one] (d) at (4,0) {2};
\node[third] (e) at (2,-.55) {4};
\draw (a)--(b)--(c)--(d)--(e)--(a);
\end{tikzpicture}\\[3pt]
$G(P):\ (0,1,1,t,0)$
\end{minipage}\hfill
\begin{minipage}[b]{.51\linewidth}\centering
\fanpicture{4}{1.45}\\[3pt]
$G(Q):\ (0,1,0,1,t)$
\end{minipage}
\end{center}
{\small\noindent\textbf{Figure 1.} Vertex numbers are matrix indices. Tuples list colors in index order. On the left, alternate $0,1$ along $1,3,5,2$ and close the cycle with $t$ at $4$. The entry $p_{42}=1$ already supplies the edge $\{2,4\}$. On the right, alternate along $1,2,3,4$ and give $5$ color $t$. We draw all possible edges. Vanishing coefficients can only delete edges.\par}

\newpage
\endgroup\begin{example}[Order six: joining two triangles]\label{six}
Take $b_1=\cdots=b_6=1$, so $c=1$. Lemma~\ref{large} gives
\[
P=\begin{pmatrix}
0&0&0&0&1&0\\0&0&0&0&1&1\\1&0&0&0&0&0\\0&1&0&0&0&0\\0&0&1&0&0&0\\0&0&0&1&0&0
\end{pmatrix},\qquad
Q=\begin{pmatrix}
0&1&0&0&0&1\\0&0&1&0&0&1\\0&0&0&1&0&1\\0&0&0&0&1&1\\0&0&0&0&0&1\\1&0&0&0&0&0
\end{pmatrix}.
\]
The first five columns of $PQ$ are $e_2,\ldots,e_6$. The sixth is the sum of the first five columns of $P$, namely $e_3+e_4+e_5+e_6+(e_1+e_2)$.

\begin{center}
\keycolors\par\bigskip
\begin{minipage}[b]{.48\linewidth}\centering
\begin{tikzpicture}[graph]
\node[zero] (a) at (0,1.72) {1};
\node[one] (b) at (0,0) {3};
\node[third] (c) at (1.6,.86) {5};
\node[zero] (d) at (3.5,.86) {2};
\node[one] (e) at (5.1,1.72) {4};
\node[third] (f) at (5.1,0) {6};
\draw (a)--(b)--(c)--(a) (d)--(e)--(f)--(d);
\draw[special] (c)--node[above,text=ink,font=\small] {$p_{25}$} (d);
\end{tikzpicture}\\[5pt]
$G(P):\ (0,0,1,1,t,t)$
\end{minipage}\hfill
\begin{minipage}[b]{.50\linewidth}\centering
\fanpicture{5}{1.35}\\[5pt]
$G(Q):\ (0,1,0,1,0,t)$
\end{minipage}
\end{center}
{\small\noindent\textbf{Figure 2.} The dashed edge comes from the correction $p_{25}=1$. Its endpoints have colors $t$ and $0$. In the right graph, $q_{61}$ and $q_{16}$ give the same undirected edge. Both graphs contain triangles, so each needs all three colors.\par}

\medskip
\noindent\textit{Coloring the first factor.}
The shift by two preserves parity. Color the odd cycle $1,3,5$ in that order with $0,1,t$. The extra edge now forbids $t$ at vertex $2$. Choose $0$ there, then $1$ at $4$ and $t$ at $6$. This completes the even cycle without changing the odd one.

\medskip
\noindent\textit{Coloring the second factor.}
Remove vertex $6$. Starting at $1$, alternate $0$ and $1$ along the remaining path. Every neighbor of $6$ now has one of these two colors, so $t$ is available at $6$.

\medskip
\noindent\textit{Reading off the commutators.}
The two tuples give
\[
 H_P=\diag(0,0,1,1,t,t),\qquad H_Q=\diag(0,1,0,1,0,t).
\]
For example, the dashed edge requires $0\cdot (K_P)_{25}-(K_P)_{25}t=1$, hence $(K_P)_{25}=-t^{-1}$. On the right, the two directions of the edge $\{1,6\}$ give $(K_Q)_{16}=-t^{-1}$ and $(K_Q)_{61}=t^{-1}$. Filling the remaining entries by Lemma~\ref{color} yields
\[
 C_6(1,1,1,1,1,1)=[H_P,K_P][H_Q,K_Q].
\]
\end{example}

\newpage
\section{An extra coordinate and the proof of the theorem}\label{secassembly}
If a scalar block is available, we can send $e_2$ back to the extra coordinate. This frees the diagonal position that required a correction in Lemma~\ref{large}.

\begin{lemma}[A single scalar block]\label{extra}
For $m\ge3$ and $d\in D$, the matrix $C_m\oplus(d)$ is a product of two matrices satisfying Lemma~\ref{color}.
\end{lemma}
\begin{proof}
Define a permutation matrix $P$ by
\[
 Pe_i=e_{i+2}\ (1\le i\le m-2),\quad Pe_{m-1}=e_1,\quad
 Pe_m=e_{m+1},\quad Pe_{m+1}=e_2.
\]
It has no fixed points and its graph has maximum degree at most two. For $Q=P^{-1}(C_m\oplus(d))$ we obtain
\[
\begin{aligned}
 Qe_1&=e_{m+1},&Qe_i&=e_{i-1}\quad(2\le i<m),\\
 Qe_m&=e_{m-1}b_1+e_{m+1}b_2+\sum_{i=1}^{m-2}e_i b_{i+2},&
 Qe_{m+1}&=e_m d.
\end{aligned}
\]
No column contributes a diagonal entry. Removing $m$ from $G(Q)$ leaves the path $m+1,1,2,\ldots,m-1$, so the coloring argument of Lemma~\ref{large} applies.
\end{proof}

\begin{lemma}[Cyclic decomposition]\label{cyclic}
Every matrix over $D$ is similar to a direct sum of companion matrices.
\end{lemma}
\begin{proof}
Let $A\in M_n(D)$, $V=D^n$ and $R=D[z]$, with $z$ central. We first present $V$ as a right $R$-module, then split this presentation into cyclic summands.

\smallskip\noindent\textit{The right module and its presentation.}
For $v\in V$ and $d_k\in D$ set
\[
 v\cdot\Bigl(\sum_k z^k d_k\Bigr)=\sum_k A^kv\,d_k.
\]
Since $A$ is right $D$-linear, $(v\cdot z^i a)\cdot z^j b=A^{i+j}v\,ab$ for $a,b\in D$. This agrees with the product $(z^i a)(z^j b)=z^{i+j}ab$ in $R$, so the action is associative. In particular $v\cdot z=Av$.

Put $B=zI_n-A$. On the free right module of polynomial columns define
\[
 \Phi:R^n\longrightarrow V,\qquad
 \Phi\Bigl(\sum_k v_kz^k\Bigr)=\sum_k A^kv_k .
\]
The map is right $D$-linear and $\Phi(fz)=A\Phi(f)=\Phi(f)\cdot z$. These identities give right $R$-linearity because $D$ and $z$ generate $R$. The restriction to constant columns is the identity, so $\Phi$ is onto.

For each constant column $v$, we have $Bv=vz-Av$ and hence $\Phi(Bv)=0$. Since the constant columns generate $R^n$, this gives $BR^n\subseteq\ker\Phi$. Conversely, modulo $BR^n$ we have $vz\equiv Av$. Repeated right multiplication by $z$ gives $vz^k\equiv A^kv$. Thus every $f$ is congruent to the constant column $\Phi(f)$, proving
\[
 \ker\Phi=BR^n,\qquad V\cong R^n/BR^n
 \quad\text{as right }R\text{-modules}.
\]

\newpage
\noindent\textit{Diagonal reduction.}
Move a nonzero entry $p$ to the upper left corner. For an entry $a$ below it, write $a=qp+r$ and subtract $q$ times the first row on the left. For an entry $a$ to its right, write $a=pq+r$ and subtract the first column multiplied by $q$ on the right. In each case $r=0$ or $\deg r<\deg p$. Indeed, if the leading coefficients of $a,p$ are $\alpha,\beta$ and $\deg a\ge\deg p$, the leading term cancels with quotient coefficient $\alpha\beta^{-1}$ in the first division and $\beta^{-1}\alpha$ in the second, since $z$ is central.

Whenever a nonzero remainder occurs, exchange rows or columns to make it the pivot and restart. Each restart strictly lowers the pivot degree. Without a restart, clearing the column takes finitely many steps, and the subsequent column operations clearing the row leave the first column unchanged. Repeating on the smaller block, stopping if it is zero, gives
\[
 B'=UBW=\diag(p_1,\ldots,p_n),\qquad U,W\in GL_n(R).
\]
Only diagonal reduction is needed here. We require neither a divisibility chain among the $p_i$ nor uniqueness of the cyclic decomposition, so no Smith normal form theorem is needed.

\smallskip\noindent\textit{The cokernel and the companion blocks.}
As $WR^n=R^n$, we have $B'R^n=UBR^n$. Left multiplication by $U$ therefore induces the right $R$-module isomorphism
\[
 R^n/BR^n\longrightarrow R^n/B'R^n,\qquad
 x+BR^n\longmapsto Ux+B'R^n ,
\]
with inverse induced by $U^{-1}$. The diagonal presentation now gives
\[
 V\cong\bigoplus_{i=1}^n R/p_iR .
\]
These are quotients by right ideals. No two-sidedness is required. A zero diagonal entry would contribute a copy of $R$, of infinite dimension over $D$, whereas a unit contributes the zero module.

For each remaining $p$, right multiplication by the inverse of its leading coefficient leaves $pR$ unchanged. Write the resulting monic polynomial as
\[
 p=z^m-\sum_{j=1}^m z^{j-1}b_j .
\]
Division in the form $f=pq+r$ gives a representative of degree less than $m$ in each coset. It is unique since every nonzero multiple $pq$ has degree at least $m$. Thus the classes of $1,z,\ldots,z^{m-1}$ form a right $D$-basis. Multiplication by $z$ on the right shifts these basis vectors and sends the last to $\sum_{j=1}^m\overline{z^{j-1}}b_j$. Its matrix is precisely $C_m$. Transporting the combined bases to $V$ gives the claimed similarity.
\end{proof}

\begin{proof}[\textbf{\color{ink}Proof of Theorem~\ref{main}}]\phantomsection\label{assemble}
For fields we use Botha's theorem \cite[Theorem~4.1]{Botha}, proved independently in Section~\ref{bothasec}. Singular matrices are covered by \cite[Proposition 4.7]{BGT}. For an invertible matrix over a noncommutative division ring all the blocks in Lemma~\ref{cyclic} are invertible.

Group the scalar blocks in pairs, using one triple if their number is odd and at least three. If there is just one scalar block, there must be another block since $n\ge2$. Join it to that block and use Lemma~\ref{three} if the other block has order two, or Lemma~\ref{extra} otherwise.

For all remaining groups and blocks use \cite[Proposition 4.2]{BGT} in order two, Lemma~\ref{three} in order three and Lemma~\ref{large} in higher orders. Taking direct sums separately in each of the four arguments and conjugating back gives the assertion.
\end{proof}

\newpage
\section{A three-color proof of Botha's theorem}\label{bothasec}

We now give a separate proof of the field result used above. Throughout this
section $F$ is an arbitrary field. We use the column formulas of
Lemmas~\ref{large} and~\ref{extra} and the cyclic decomposition of
Lemma~\ref{cyclic}. All three calculations apply over $F$. We do not invoke
Theorem~\ref{main} or either of the reductions for singular matrices and
matrices of order three.

\begin{theorem}[Botha {\cite[Theorem~4.1]{Botha}}]\label{bothathm}
For $n\ge2$ and $A\in M_n(F)$ there exist $X,Y,Z,W\in M_n(F)$ such that
$A=[X,Y][Z,W]$.
\end{theorem}

\subsection{A third label over the two-element field}
A triangle needs three colors. Over $\F_2$ only two scalar labels are
available, but a color shared by several vertices can carry a matrix.
We first construct that matrix and then solve the commutator equation.

\begin{lemma}\label{blockcolor}
Let $m\ge4$. If $M\in M_m(F)$ has zero diagonal and $G(M)$ admits a
proper three-coloring, then $M$ is a commutator.
\end{lemma}
\begin{proof}
One color occurs $r\ge2$ times. We need an $r$ by $r$ matrix $T$ for
which $T$ and $T-I$ are invertible. For sizes two and three use
\[
 T_2=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad
 T_3=\begin{pmatrix}0&0&1\\1&0&1\\0&1&0\end{pmatrix}.
\]
To compute the inverses, write the output coordinates as $a,b,c$.
For $T_2$ we have $(y,x+y)=(a,b)$, whence $(x,y)=(b-a,a)$.
For $T_2-I$ we have $(y-x,x)=(a,b)$, whence $(x,y)=(b,a+b)$.
For $T_3$ the equations $z=a$, $x+z=b$, $y=c$ give
$(x,y,z)=(b-a,c,a)$. For $T_3-I$ the equations are
\[
 z-x=a,\qquad x-y+z=b,\qquad y-z=c.
\]
Substituting $x=z-a$ and $y=z+c$ into the middle equation gives
$z-a-c=b$. Thus $z=a+b+c$, $x=b+c$ and $y=a+b+2c$.
These formulas involve no division. For even $r$ take $r/2$ copies of
$T_2$ in direct sum. For odd $r$ take one $T_3$ and $(r-3)/2$ copies of $T_2$.

Order the color classes by putting the repeated color first. Every
diagonal block vanishes, since its vertices form an independent set
and the diagonal of $M$ is zero. With the remaining class sizes $s,t$ put
\[
 M=\begin{pmatrix}0&B&C\\D&0&E\\G&J&0\end{pmatrix},\quad
 H=\diag(T,0_s,I_t),\quad
 K=\begin{pmatrix}
 0&T^{-1}B&(T-I)^{-1}C\\
 -DT^{-1}&0&-E\\
 -G(T-I)^{-1}&J&0
 \end{pmatrix}.
\]
Empty classes simply omit the corresponding rows and columns of blocks.
Writing $S=(T-I)^{-1}$, multiplication gives
\[
 HK=\begin{pmatrix}0&B&TSC\\0&0&0\\-GS&J&0\end{pmatrix},
 \qquad
 KH=\begin{pmatrix}0&0&SC\\-D&0&-E\\-GST&0&0\end{pmatrix}.
\]
The two entries involving $S$ reduce to
$TSC-SC=(T-I)SC=C$ and $-GS+GST=GS(T-I)=G$.
Subtracting the other four off-diagonal blocks gives $B,D,E,J$,
respectively. Hence $[H,K]=M$. Conjugating both arguments by the
inverse permutation restores the original vertex order.
\end{proof}

\subsection{A complete calculation over \texorpdfstring{$\F_2$}{F2}}
Consider $A=C_4(1,0,1,1)$. In Lemma~\ref{large} the correction is
$c=0$. The columns of $P$ are $e_3,e_4,e_1,e_2$, and those of $Q$ are
$e_4,e_1,e_2,e_1+e_2+e_3$. Thus
\[
 P=\begin{pmatrix}0&0&1&0\\0&0&0&1\\1&0&0&0\\0&1&0&0\end{pmatrix},
 \qquad Q=\begin{pmatrix}0&1&0&1\\0&0&1&1\\0&0&0&1\\1&0&0&0\end{pmatrix}.
\]
The edges of $G(Q)$ are $12,23,14,24,34$. The triangle $124$
forces three colors. Vertices $1$ and $3$ can share a color.
\begin{center}
\begin{tikzpicture}[graph]
\node[zero] (a) at (0,1.5) {1};
\node[one] (b) at (2,1.5) {3};
\node[zero] (c) at (0,0) {2};
\node[one] (d) at (2,0) {4};
\draw (a)--(b) (c)--(d);
\node[draw=none] at (1,-.65) {$G(P)$};
\node[third] (e) at (4.2,.75) {1};
\node[zero] (f) at (5.9,1.55) {2};
\node[third] (g) at (7.6,.75) {3};
\node[one] (h) at (5.9,-.05) {4};
\draw (e)--(f)--(g)--(h)--(e) (f)--(h);
\node[draw=none] at (5.9,-.65) {$G(Q)$};
\end{tikzpicture}

\small \textcolor{bluezero}{Blue $=0$}\qquad
\textcolor{redone}{Orange $=1$}\qquad
\textcolor{greent}{Green $=T_2$ on $(1,3)$}
\end{center}
For $P$ take $X=\diag(0,0,1,1)$ and $Y=P$. Left multiplication
keeps the last two rows, right multiplication keeps the last two columns.
In characteristic two subtraction is addition, so
\[
 XY-YX=
 \begin{pmatrix}0&0&0&0\\0&0&0&0\\1&0&0&0\\0&1&0&0\end{pmatrix}
 +\begin{pmatrix}0&0&1&0\\0&0&0&1\\0&0&0&0\\0&0&0&0\end{pmatrix}=P.
\]
For $Q$ use the ordered basis $(e_1,e_3,e_2,e_4)$, indicated by primes.
Here $T_2^{-1}=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$
and $(T_2-I)^{-1}=T_2$. The four blocks touching the repeated class give
\[
\begin{aligned}
 T_2^{-1}\binom10&=\binom11,& T_2\binom11&=\binom10,\\
 (0,1)T_2^{-1}&=(1,0),& (1,0)T_2&=(0,1).
\end{aligned}
\]
The remaining entries are $q_{24}=1$ and $q_{42}=0$. Consequently
\[
 Z'=\begin{pmatrix}0&1&0&0\\1&1&0&0\\0&0&0&0\\0&0&0&1\end{pmatrix},
 \qquad W'=\begin{pmatrix}0&0&1&1\\0&0&1&0\\1&0&0&1\\0&1&0&0\end{pmatrix}.
\]
Multiplying in both orders gives
\[
 [Z',W']=
 \begin{pmatrix}0&0&1&0\\0&0&0&1\\0&0&0&0\\0&1&0&0\end{pmatrix}
 +\begin{pmatrix}0&0&0&1\\0&0&0&0\\0&1&0&1\\1&1&0&0\end{pmatrix}
 =\begin{pmatrix}0&0&1&1\\0&0&0&1\\0&1&0&1\\1&0&0&0\end{pmatrix}=Q'.
\]
Swapping rows $2,3$ and columns $2,3$ in both arguments gives
\[
 Z=\begin{pmatrix}0&0&1&0\\0&0&0&0\\1&0&1&0\\0&0&0&1\end{pmatrix},
 \qquad W=\begin{pmatrix}0&1&0&1\\1&0&0&1\\0&1&0&0\\0&0&1&0\end{pmatrix}.
\]
Thus $[Z,W]=Q$. Finally $P$ takes the rows of $Q$ in order $3,4,1,2$,
so the complete product is
\[
 [X,Y][Z,W]=PQ=
 \begin{pmatrix}0&0&0&1\\1&0&0&0\\0&1&0&1\\0&0&1&1\end{pmatrix}
 =C_4(1,0,1,1).
\]

\subsection{The small blocks}
The repeated color in Lemma~\ref{blockcolor} need not exist in order
three. We handle the small blocks directly, including in characteristic two.

\begin{lemma}\label{bothasmall}
Every matrix of order two is a product of two commutators.
In order three the same holds for $C_3(a,b,c)$, $C_2(a,b)\oplus(d)$
and $\diag(a,b,c)$.
\end{lemma}
\begin{proof}
First let $L=\left(\begin{smallmatrix}r&s\\t&-r\end{smallmatrix}\right)$.
We express $L=[V,W]$ with $V$ invertible. Write $E_{ij}$ for the
two-by-two matrix units. If $s=0$, take $V=I+E_{21}$ and
$W=-rE_{12}-tE_{22}$. The identity part cancels and
\[
 E_{21}W-WE_{21}=-rE_{22}-(-rE_{11}-tE_{21})=L.
\]
If $t=0$, take $V=I+E_{12}$ and $W=rE_{21}+sE_{22}$. Then
$E_{12}W-WE_{12}=rE_{11}+sE_{12}-rE_{22}=L$.
In both cases $(I+E_{ij})^{-1}=I-E_{ij}$ since $E_{ij}^2=0$.
If $st\ne0$, take
\[
 V=\begin{pmatrix}0&-s\\t&0\end{pmatrix},\qquad
 W=\begin{pmatrix}1&-r/t\\0&0\end{pmatrix}.
\]
Here $\det V=st\ne0$ and
\[
 VW-WV=\begin{pmatrix}0&0\\t&-r\end{pmatrix}
       -\begin{pmatrix}-r&-s\\0&0\end{pmatrix}=L.
\]

For $A=\left(\begin{smallmatrix}r&s\\t&u\end{smallmatrix}\right)$
we choose a trace-zero involution $P$ such that $PA$ has trace zero.
If $t\ne0$, put $x=(u-r)/t$. Then
\[
 P=\begin{pmatrix}1&x\\0&-1\end{pmatrix},\qquad
 PA=\begin{pmatrix}r+xt&s+xu\\-t&-u\end{pmatrix}
   =\begin{pmatrix}u&s+xu\\-t&-u\end{pmatrix}.
\]
If $t=0$ and $s\ne0$, put $x=(u-r)/s$. Now
\[
 P=\begin{pmatrix}1&0\\x&-1\end{pmatrix},\qquad
 PA=\begin{pmatrix}r&s\\xr&xs-u\end{pmatrix}
   =\begin{pmatrix}r&s\\xr&-r\end{pmatrix}.
\]
In either square $P^2$ the diagonal entries are $1,1$ and the only
possibly nonzero off-diagonal entry is $x-x=0$. If $s=t=0$,
$P=E_{12}+E_{21}$ gives $P^2=E_{11}+E_{22}$ and $PA=uE_{12}+rE_{21}$.
Thus $A=P(PA)$ has the required form in all three cases.

For order three we first show that a matrix with one zero diagonal
entry and the other two summing to zero is a commutator.
Move the zero to the first position by a simultaneous permutation.
The lower block is the matrix $L=[V,W]$ just treated. For a row $R$
and a column $S$ we obtain
\[
\begin{aligned}
 &\left[\begin{pmatrix}0&0\\0&V\end{pmatrix},
         \begin{pmatrix}0&-RV^{-1}\\V^{-1}S&W\end{pmatrix}\right]\\
 &\qquad=\begin{pmatrix}0&0\\S&VW\end{pmatrix}
          -\begin{pmatrix}0&-R\\0&WV\end{pmatrix}
        =\begin{pmatrix}0&R\\S&L\end{pmatrix}.
\end{aligned}
\]
We give the factors below. Each satisfies this diagonal condition.
Let $U$ send a list of rows $(R_1,R_2,R_3)$ to $(R_2,R_3,R_1)$
by left multiplication. In particular
\[
 U=\begin{pmatrix}0&1&0\\0&0&1\\1&0&0\end{pmatrix},\qquad
 U\begin{pmatrix}0&0&c\\a&0&0\\0&b&0\end{pmatrix}
 =\begin{pmatrix}a&0&0\\0&b&0\\0&0&c\end{pmatrix}.
\]
For the companion block with $b=0$ the same row permutation gives
\[
 U\begin{pmatrix}0&1&c\\0&0&a\\1&0&0\end{pmatrix}
 =\begin{pmatrix}0&0&a\\1&0&0\\0&1&c\end{pmatrix}.
\]
For $b\ne0$ the product is
\[
 \begin{pmatrix}1&0&0\\0&0&1\\0&-b^{-1}&-1\end{pmatrix}
 \begin{pmatrix}0&0&a\\-b&-b&-b(b+c)\\1&0&b\end{pmatrix}
 =\begin{pmatrix}0&0&a\\1&0&b\\0&1&c\end{pmatrix}.
\]
Indeed the first two rows are rows one and three of the second factor.
The last row is
$-b^{-1}(-b,-b,-b(b+c))-(1,0,b)=(1,1,b+c)-(1,0,b)=(0,1,c)$.

For $C_2(a,b)\oplus(d)$ with $b=0$ the product is
\[
 \begin{pmatrix}1&0&0\\0&0&1\\0&1&-1\end{pmatrix}
 \begin{pmatrix}0&a&0\\1&0&d\\1&0&0\end{pmatrix}
 =\begin{pmatrix}0&a&0\\1&0&0\\0&0&d\end{pmatrix},
\]
where the last row is $(1,0,d)-(1,0,0)=(0,0,d)$.
For $b\ne0$ the first two output rows are rows three and one, and
the last is $b^{-1}(1,b,0)+(-b^{-1},-1,d)=(0,0,d)$. Hence
\[
 \begin{pmatrix}0&0&1\\1&0&0\\b^{-1}&1&0\end{pmatrix}
 \begin{pmatrix}1&b&0\\-b^{-1}&-1&d\\0&a&0\end{pmatrix}
 =\begin{pmatrix}0&a&0\\1&b&0\\0&0&d\end{pmatrix}.
\]
\end{proof}

\newpage\subsection{Singular blocks and assembly}
\begin{proof}[Proof of Theorem~\ref{bothathm}]
Apply Lemma~\ref{cyclic} over $F$. For $m\ge4$ and $b_1\ne0$ the
column formulas of Lemma~\ref{large} give $C_m=PQ$. Its graph argument
constructs proper three-colorings before assigning any field elements.
Thus Lemma~\ref{blockcolor} applies to both factors even over $\F_2$.

If $b_1=0$, put $\widehat C=C_m(1,b_2,\ldots,b_m)$ and
$R=\diag(0,1,\ldots,1)$. The first $m-1$ columns of $\widehat C$
are $e_2,\ldots,e_m$, all fixed by $R$. Its last column becomes
\[
 R(e_1+e_2b_2+\cdots+e_mb_m)=e_2b_2+\cdots+e_mb_m.
\]
Writing $\widehat C=PQ$ as above gives $C_m=(RP)Q$.
The first row of $RP$ is zero and every other row is unchanged.
Its diagonal is still zero and $G(RP)$ is a subgraph of $G(P)$.
The same coloring therefore gives a commutator for $RP$.

Pair the scalar summands. If their number is odd and at least three,
set aside a triple first. Lemma~\ref{bothasmall} handles these pairs
and triples, as well as individual blocks of orders two and three.
If there is exactly one scalar summand $(d)$, the assumption $n\ge2$
ensures that some $C_m$ with $m\ge2$ is available. Use
Lemma~\ref{bothasmall} for $m=2$. For $m\ge3$ the two graphs in
Lemma~\ref{extra} have $m+1\ge4$ vertices. Lemma~\ref{blockcolor}
therefore converts both factors of $C_m\oplus(d)$ into commutators.

Finally let $S^{-1}AS=\bigoplus_i [X_i,Y_i][Z_i,W_i]$ and write
$X=\bigoplus_i X_i$, with the analogous convention for $Y,Z,W$.
Block multiplication gives $[X,Y]=\bigoplus_i[X_i,Y_i]$ and likewise
for $[Z,W]$. Inserting $S^{-1}S=I$ between consecutive factors gives
\[
 A=S[X,Y][Z,W]S^{-1}
  =[SXS^{-1},SYS^{-1}][SZS^{-1},SWS^{-1}].
\]
This completes the proof over every field.
\end{proof}

\newpage
\section{Formal verification in Lean 4}\label{leanproof}

\noindent\textbf{Theorem~\ref{main} has been fully formalized in Lean 4.}
The declaration \texttt{BGT.question46} in \texttt{BGT/Main.lean} proves the
statement for every division ring $D$, every $n\ge2$ and every $A\in M_n(D)$.
Its expanded form, \texttt{BGT.factorization}, is
\[
 \exists\,X,Y,Z,W\in M_n(D),\qquad A=(XY-YX)(ZW-WZ).
\]
The theorem requires no assumption on the center, the characteristic or
the invertibility of $A$. The Lean repository~\cite{LeanRepo}
contains the proof sources, the axiom audit and build instructions for Lean 4.36.0 and Mathlib.

\medskip\noindent\textbf{Formalized results.}
The table lists all seven declarations audited in \texttt{BGT/Main.lean}.
The formalization also proves the earlier results relevant to this question.
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.35\linewidth}@{\hspace{.016\linewidth}}p{.244\linewidth}@{\hspace{.016\linewidth}}p{.374\linewidth}@{}}
\hline
\textbf{Theorem in Lean} & \textbf{Theorem in Paper} & \textbf{Explanation}\\
\hline
\textcolor{ink}{\texttt{\textbf{BGT.question46}}} &
\textbf{Theorem~\ref{main}} \textbf{(Main)} &
Every matrix of order $n\ge2$ over any division ring is a product of two commutators.\\
\texttt{BGT.factorization} & Theorem~\ref{main} &
Gives the four witnesses $X,Y,Z,W$ in the displayed identity.\\
\texttt{BGT.BlockColor.isComm} & Lemma~\ref{blockcolor} &
Extends the three-color lemma for $m\ge4$ to all division rings.\\
{\footnotesize\texttt{BGT.OrderTwo.proposition42}} &
\cite[Prop.~4.2]{BGT} &
In order two, $A=P[V,W]$ with $P$ an invertible commutator and $V$ invertible.\\
\texttt{BGT.botha} & Theorem~\ref{bothathm}\newline \cite[Thm.~4.1]{Botha} &
Specializes Theorem~\ref{main} to every field, including $\mathbb F_2$.\\
\texttt{BGT.fieldCase} & Theorem~\ref{bothathm} &
Expresses the same result for a division ring with commutative multiplication.\\
\texttt{BGT.proposition47} & \cite[Prop.~4.7]{BGT} &
Restricts Theorem~\ref{main} to singular matrices.\\
\hline
\end{tabular}
\end{center}

\noindent\textbf{Direction of the proof.}
Lean proves the order-two result directly. It combines cyclic decomposition
with the block labels of Section~\ref{bothasec} and explicit small blocks.
Erasing the first row of the left factor handles a vanishing first
coefficient. This gives a single proof of \texttt{BGT.question46}.
Botha's theorem follows by specializing to fields, and Proposition~4.7
by restricting to singular matrices. Neither is a hypothesis of the main theorem.

\medskip\noindent\textbf{Axiom audit.}
For each declaration above, Lean's \texttt{\#print axioms} command
reported exactly the same three dependencies. For example,
\begin{flushleft}\small\ttfamily
\#print axioms BGT.question46\\
'BGT.question46' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{flushleft}
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.265\linewidth}@{\hspace{.02\linewidth}}p{.295\linewidth}@{\hspace{.02\linewidth}}p{.40\linewidth}@{}}
\hline
\textbf{Lean axiom} & \textbf{Statement} & \textbf{Meaning}\\
\hline
\texttt{propext} & $(P\leftrightarrow Q)\to P=Q$ &
Logically equivalent propositions are equal.\\
\texttt{Classical.choice} & $\mathrm{Nonempty}(\alpha)\to\alpha$ &
Select an element of any inhabited type.\\
\texttt{Quot.sound} & $r(a,b)\to [a]_r=[b]_r$ &
Related elements have equal images in the quotient.\\
\hline
\end{tabular}
\end{center}
\noindent The audit reports neither \texttt{sorryAx} nor any additional
axiom. The Python examples play no role in the formal proof.

\newpage\section{What changes when a coefficient vanishes?}
The following twelve cases use the same numbering as the Python script. Each tuple lists colors in vertex order. A dashed edge marks a new adjacency created by $c$. We write $13$ for $\{1,3\}$ and similarly for other pairs.
\begin{center}\keycolors\end{center}
\medskip\noindent\phantomsection\label{case1}\textbf{Case 1.}\quad $C_{4}(1,1,1,1)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (2.400,0.354) {1};
\node[zero] (v2) at (-0.769,1.105) {3};
\node[one] (v1) at (-2.400,-0.354) {2};
\node[zero] (v3) at (0.769,-1.105) {4};
\draw (v0)--(v2);
\draw[special] (v1)--(v2);
\draw (v1)--(v3);
\end{tikzpicture}\\[3pt]$G(P):\ (1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (0.000,0.000) {1};
\node[third] (v1) at (2.925,0.000) {2};
\node[one] (v2) at (5.850,0.000) {3};
\node[zero] (v3) at (2.925,2.150) {4};
\draw (v0)--(v1);
\draw (v0)--(v3);
\draw (v1)--(v2);
\draw (v1)--(v3);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(Q):\ (1,t,1,0)$\end{minipage}
\par\smallskip{\small\noindent The two transpositions give edges $13$ and $24$. The correction joins them into the path $1,3,2,4$. On the right, $1,2,4$ form a triangle.\par}\medskip
\medskip\noindent\phantomsection\label{case2}\textbf{Case 2.}\quad $C_{4}(1,0,0,0)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (2.400,0.354) {1};
\node[zero] (v2) at (-0.769,1.105) {3};
\node[one] (v1) at (-2.400,-0.354) {2};
\node[zero] (v3) at (0.769,-1.105) {4};
\draw (v0)--(v2);
\draw (v1)--(v3);
\end{tikzpicture}\\[3pt]$G(P):\ (1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (0.000,0.000) {1};
\node[zero] (v1) at (2.925,0.000) {2};
\node[one] (v2) at (5.850,0.000) {3};
\node[zero] (v3) at (2.925,2.150) {4};
\draw (v0)--(v1);
\draw (v0)--(v3);
\draw (v1)--(v2);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(Q):\ (1,0,1,0)$\end{minipage}
\par\smallskip{\small\noindent With $b_2=0$ the bridge disappears. In $Q$ the last column has only one nonzero entry. Both factors now admit two colors.\par}\medskip
\medskip\noindent\phantomsection\label{case3}\textbf{Case 3.}\quad $C_{5}(2,-3,0,1,4)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[third] (v0) at (2.400,0.354) {1};
\node[one] (v2) at (0.010,1.160) {3};
\node[zero] (v4) at (-2.393,0.363) {5};
\node[one] (v1) at (-1.490,-0.936) {2};
\node[zero] (v3) at (1.473,-0.941) {4};
\draw (v0)--(v2);
\draw (v0)--(v3);
\draw (v1)--(v3);
\draw (v1)--(v4);
\draw (v2)--(v4);
\end{tikzpicture}\\[3pt]$G(P):\ (t,1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[third] (v0) at (0.000,0.000) {1};
\node[one] (v1) at (1.950,0.000) {2};
\node[third] (v2) at (3.900,0.000) {3};
\node[one] (v3) at (5.850,0.000) {4};
\node[zero] (v4) at (2.925,2.150) {5};
\draw (v0)--(v1);
\draw (v0)--(v4);
\draw (v1)--(v2);
\draw (v1)--(v4);
\draw (v2)--(v3);
\draw (v2)--(v4);
\draw (v3)--(v4);
\end{tikzpicture}\\[3pt]$G(Q):\ (t,1,t,1,0)$\end{minipage}
\par\smallskip{\small\noindent Here $c=-3/2$. The correction shares an edge with the shift. Although $b_3=0$, the edge $\{1,5\}$ survives because $q_{51}=1$.\par}\medskip
\newpage\section{Odd and even orders}
All coefficients are one. The shift by two gives one cycle in odd order and two in even order. The graph on the right is always a path joined to a single vertex.
\begin{center}\keycolors\end{center}
\medskip\noindent\phantomsection\label{case4}\textbf{Case 4.}\quad $C_{7}(1,1,1,1,1,1,1)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (2.400,0.354) {1};
\node[zero] (v2) at (0.895,1.084) {3};
\node[one] (v4) at (-1.283,0.998) {5};
\node[zero] (v6) at (-2.496,0.160) {7};
\node[third] (v1) at (-1.829,-0.798) {2};
\node[one] (v3) at (0.215,-1.156) {4};
\node[zero] (v5) at (2.097,-0.643) {6};
\draw (v0)--(v2);
\draw (v0)--(v5);
\draw (v1)--(v3);
\draw[special] (v1)--(v5);
\draw (v1)--(v6);
\draw (v2)--(v4);
\draw (v3)--(v5);
\draw (v4)--(v6);
\end{tikzpicture}\\[3pt]$G(P):\ (1,t,0,1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[third] (v0) at (0.000,0.000) {1};
\node[one] (v1) at (1.170,0.000) {2};
\node[third] (v2) at (2.340,0.000) {3};
\node[one] (v3) at (3.510,0.000) {4};
\node[third] (v4) at (4.680,0.000) {5};
\node[one] (v5) at (5.850,0.000) {6};
\node[zero] (v6) at (2.925,2.150) {7};
\draw (v0)--(v1);
\draw (v0)--(v6);
\draw (v1)--(v2);
\draw (v1)--(v6);
\draw (v2)--(v3);
\draw (v2)--(v6);
\draw (v3)--(v4);
\draw (v3)--(v6);
\draw (v4)--(v5);
\draw (v4)--(v6);
\draw (v5)--(v6);
\end{tikzpicture}\\[3pt]$G(Q):\ (t,1,t,1,t,1,0)$\end{minipage}
\par\smallskip{\small\noindent The shift visits $1,3,5,7,2,4,6$ before returning to $1$. The chord $\{2,6\}$ joins distinct colors $t$ and $0$.\par}\medskip
\medskip\noindent\phantomsection\label{case5}\textbf{Case 5.}\quad $C_{8}(1,1,1,1,1,1,1,1)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (2.400,0.354) {1};
\node[zero] (v2) at (1.153,1.031) {3};
\node[one] (v4) at (-0.769,1.105) {5};
\node[zero] (v6) at (-2.241,0.531) {7};
\node[one] (v1) at (-2.400,-0.354) {2};
\node[zero] (v3) at (-1.153,-1.031) {4};
\node[one] (v5) at (0.769,-1.105) {6};
\node[zero] (v7) at (2.241,-0.531) {8};
\draw (v0)--(v2);
\draw (v0)--(v6);
\draw (v1)--(v3);
\draw[special] (v1)--(v6);
\draw (v1)--(v7);
\draw (v2)--(v4);
\draw (v3)--(v5);
\draw (v4)--(v6);
\draw (v5)--(v7);
\end{tikzpicture}\\[3pt]$G(P):\ (1,1,0,0,1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (0.000,0.000) {1};
\node[third] (v1) at (0.975,0.000) {2};
\node[one] (v2) at (1.950,0.000) {3};
\node[third] (v3) at (2.925,0.000) {4};
\node[one] (v4) at (3.900,0.000) {5};
\node[third] (v5) at (4.875,0.000) {6};
\node[one] (v6) at (5.850,0.000) {7};
\node[zero] (v7) at (2.925,2.150) {8};
\draw (v0)--(v1);
\draw (v0)--(v7);
\draw (v1)--(v2);
\draw (v1)--(v7);
\draw (v2)--(v3);
\draw (v2)--(v7);
\draw (v3)--(v4);
\draw (v3)--(v7);
\draw (v4)--(v5);
\draw (v4)--(v7);
\draw (v5)--(v6);
\draw (v5)--(v7);
\draw (v6)--(v7);
\end{tikzpicture}\\[3pt]$G(Q):\ (1,t,1,t,1,t,1,0)$\end{minipage}
\par\smallskip{\small\noindent Each parity class forms a four-cycle. Joining them at $2$ and $7$ preserves bipartiteness. The right graph still contains a triangle.\par}\medskip
\medskip\noindent\phantomsection\label{case6}\textbf{Case 6.}\quad $C_{9}(1,1,1,1,1,1,1,1,1)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[third] (v0) at (2.400,0.354) {1};
\node[one] (v2) at (1.344,0.981) {3};
\node[zero] (v4) at (-0.340,1.149) {5};
\node[one] (v6) at (-1.866,0.780) {7};
\node[zero] (v8) at (-2.518,0.045) {9};
\node[one] (v1) at (-1.992,-0.710) {2};
\node[zero] (v3) at (-0.534,-1.134) {4};
\node[one] (v5) at (1.174,-1.026) {6};
\node[zero] (v7) at (2.333,-0.439) {8};
\draw (v0)--(v2);
\draw (v0)--(v7);
\draw (v1)--(v3);
\draw[special] (v1)--(v7);
\draw (v1)--(v8);
\draw (v2)--(v4);
\draw (v3)--(v5);
\draw (v4)--(v6);
\draw (v5)--(v7);
\draw (v6)--(v8);
\end{tikzpicture}\\[3pt]$G(P):\ (t,1,1,0,0,1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[third] (v0) at (0.000,0.000) {1};
\node[one] (v1) at (0.836,0.000) {2};
\node[third] (v2) at (1.671,0.000) {3};
\node[one] (v3) at (2.507,0.000) {4};
\node[third] (v4) at (3.343,0.000) {5};
\node[one] (v5) at (4.179,0.000) {6};
\node[third] (v6) at (5.014,0.000) {7};
\node[one] (v7) at (5.850,0.000) {8};
\node[zero] (v8) at (2.925,2.150) {9};
\draw (v0)--(v1);
\draw (v0)--(v8);
\draw (v1)--(v2);
\draw (v1)--(v8);
\draw (v2)--(v3);
\draw (v2)--(v8);
\draw (v3)--(v4);
\draw (v3)--(v8);
\draw (v4)--(v5);
\draw (v4)--(v8);
\draw (v5)--(v6);
\draw (v5)--(v8);
\draw (v6)--(v7);
\draw (v6)--(v8);
\draw (v7)--(v8);
\end{tikzpicture}\\[3pt]$G(Q):\ (t,1,t,1,t,1,t,1,0)$\end{minipage}
\par\smallskip{\small\noindent The left cycle has odd length again. On the right, vertex $9$ sees the entire path, whose colors alternate between $t$ and $1$.\par}\medskip
\newpage\section{Adjoining one scalar block}
For $C_m\oplus(d)$ the last vertex is the extra coordinate. The hub of the right graph is now $m$, and the path starts at $m+1$.
\begin{center}\keycolors\end{center}
\medskip\noindent\phantomsection\label{case7}\textbf{Case 7.}\quad $C_{3}(1,1,1)\oplus(1)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[zero] (v0) at (2.400,0.354) {1};
\node[one] (v2) at (-0.769,1.105) {3};
\node[zero] (v3) at (-2.400,-0.354) {4};
\node[one] (v1) at (0.769,-1.105) {2};
\draw (v0)--(v1);
\draw (v0)--(v2);
\draw (v1)--(v3);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(P):\ (0,1,1,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[zero] (v3) at (0.000,0.000) {4};
\node[third] (v0) at (2.925,0.000) {1};
\node[zero] (v1) at (5.850,0.000) {2};
\node[one] (v2) at (2.925,2.150) {3};
\draw (v0)--(v1);
\draw (v0)--(v2);
\draw (v0)--(v3);
\draw (v1)--(v2);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(Q):\ (t,0,1,0)$\end{minipage}
\par\smallskip{\small\noindent The extra index is $4$. Removing vertex $3$ on the right leaves $4,1,2$ in path order. Vertices $3$ and $4$ need only one edge between them.\par}\medskip
\medskip\noindent\phantomsection\label{case8}\textbf{Case 8.}\quad $C_{3}(0,1,0)\oplus(0)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[zero] (v0) at (2.400,0.354) {1};
\node[one] (v2) at (-0.769,1.105) {3};
\node[zero] (v3) at (-2.400,-0.354) {4};
\node[one] (v1) at (0.769,-1.105) {2};
\draw (v0)--(v1);
\draw (v0)--(v2);
\draw (v1)--(v3);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(P):\ (0,1,1,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[zero] (v3) at (0.000,0.000) {4};
\node[one] (v0) at (2.925,0.000) {1};
\node[zero] (v1) at (5.850,0.000) {2};
\node[one] (v2) at (2.925,2.150) {3};
\draw (v0)--(v1);
\draw (v0)--(v3);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(Q):\ (1,0,1,0)$\end{minipage}
\par\smallskip{\small\noindent Both blocks are singular. Here $q_{43}=1$ but $q_{34}=0$. The edge survives, and the right graph is the path $2,1,4,3$.\par}\medskip
\medskip\noindent\phantomsection\label{case9}\textbf{Case 9.}\quad $C_{5}(1,0,1,0,1)\oplus(-1)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (2.400,0.354) {1};
\node[zero] (v2) at (0.534,1.134) {3};
\node[one] (v4) at (-1.866,0.780) {5};
\node[zero] (v5) at (-2.400,-0.354) {6};
\node[one] (v1) at (-0.534,-1.134) {2};
\node[zero] (v3) at (1.866,-0.780) {4};
\draw (v0)--(v2);
\draw (v0)--(v3);
\draw (v1)--(v3);
\draw (v1)--(v5);
\draw (v2)--(v4);
\draw (v4)--(v5);
\end{tikzpicture}\\[3pt]$G(P):\ (1,1,0,0,1,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v5) at (0.000,0.000) {6};
\node[third] (v0) at (1.462,0.000) {1};
\node[zero] (v1) at (2.925,0.000) {2};
\node[third] (v2) at (4.387,0.000) {3};
\node[one] (v3) at (5.850,0.000) {4};
\node[zero] (v4) at (2.925,2.150) {5};
\draw (v0)--(v1);
\draw (v0)--(v4);
\draw (v0)--(v5);
\draw (v1)--(v2);
\draw (v2)--(v3);
\draw (v2)--(v4);
\draw (v3)--(v4);
\draw (v4)--(v5);
\end{tikzpicture}\\[3pt]$G(Q):\ (t,0,t,1,0,1)$\end{minipage}
\par\smallskip{\small\noindent The coefficient $b_2$ vanishes, but $d=-1$ supplies the edge $\{5,6\}$. The left permutation gives the cycle $1,3,5,6,2,4,1$.\par}\medskip
\newpage\section{Noncommuting coefficients}
Work over the rational Hamilton quaternions with $i^2=j^2=k^2=ijk=-1$. The third color is $t=i$. All coefficients and inverses are computed exactly.
\begin{center}\keycolors\end{center}
\medskip\noindent\phantomsection\label{case10}\textbf{Case 10.}\quad $C_{4}(i,j,k,1)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (2.400,0.354) {1};
\node[zero] (v2) at (-0.769,1.105) {3};
\node[one] (v1) at (-2.400,-0.354) {2};
\node[zero] (v3) at (0.769,-1.105) {4};
\draw (v0)--(v2);
\draw[special] (v1)--(v2);
\draw (v1)--(v3);
\end{tikzpicture}\\[3pt]$G(P):\ (1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (0.000,0.000) {1};
\node[third] (v1) at (2.925,0.000) {2};
\node[one] (v2) at (5.850,0.000) {3};
\node[zero] (v3) at (2.925,2.150) {4};
\draw (v0)--(v1);
\draw (v0)--(v3);
\draw (v1)--(v2);
\draw (v1)--(v3);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(Q):\ (1,t,1,0)$\end{minipage}
\par\smallskip{\small\noindent Here $ji^{-1}=k$. The right graph forces three colors. We compute all four commutator arguments for this example below.\par}\medskip
\medskip\noindent\phantomsection\label{case11}\textbf{Case 11.}\quad $C_{5}(1+i,j,i,0,k)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[third] (v0) at (2.400,0.354) {1};
\node[one] (v2) at (0.010,1.160) {3};
\node[zero] (v4) at (-2.393,0.363) {5};
\node[one] (v1) at (-1.490,-0.936) {2};
\node[zero] (v3) at (1.473,-0.941) {4};
\draw (v0)--(v2);
\draw (v0)--(v3);
\draw (v1)--(v3);
\draw (v1)--(v4);
\draw (v2)--(v4);
\end{tikzpicture}\\[3pt]$G(P):\ (t,1,1,0,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[one] (v0) at (0.000,0.000) {1};
\node[zero] (v1) at (1.950,0.000) {2};
\node[third] (v2) at (3.900,0.000) {3};
\node[one] (v3) at (5.850,0.000) {4};
\node[zero] (v4) at (2.925,2.150) {5};
\draw (v0)--(v1);
\draw (v0)--(v4);
\draw (v1)--(v2);
\draw (v2)--(v3);
\draw (v2)--(v4);
\draw (v3)--(v4);
\end{tikzpicture}\\[3pt]$G(Q):\ (1,0,t,1,0)$\end{minipage}
\par\smallskip{\small\noindent Since $(1+i)^{-1}=(1-i)/2$, the correction is $(j+k)/2$. Reversing the order changes the sign of the $k$ component.\par}\medskip
\medskip\noindent\phantomsection\label{case12}\textbf{Case 12.}\quad $C_{3}(j,k,i)\oplus(1+j)$\par\smallskip\noindent
\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[zero] (v0) at (2.400,0.354) {1};
\node[one] (v2) at (-0.769,1.105) {3};
\node[zero] (v3) at (-2.400,-0.354) {4};
\node[one] (v1) at (0.769,-1.105) {2};
\draw (v0)--(v1);
\draw (v0)--(v2);
\draw (v1)--(v3);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(P):\ (0,1,1,0)$\end{minipage}\hfill\begin{minipage}[b]{.49\linewidth}\centering\begin{tikzpicture}[graph]
\node[zero] (v3) at (0.000,0.000) {4};
\node[third] (v0) at (2.925,0.000) {1};
\node[zero] (v1) at (5.850,0.000) {2};
\node[one] (v2) at (2.925,2.150) {3};
\draw (v0)--(v1);
\draw (v0)--(v2);
\draw (v0)--(v3);
\draw (v1)--(v2);
\draw (v2)--(v3);
\end{tikzpicture}\\[3pt]$G(Q):\ (t,0,1,0)$\end{minipage}
\par\smallskip{\small\noindent The scalar $1+j$ acts on the last coordinate. With $h_3=1$ and $h_4=0$, the entry $w_{34}=1+j$ gives the required $q_{34}$.\par}\medskip
\newpage
\section{A complete quaternion factorization}\label{worked}
In Case 10 the equality $ki=j$ determines the correction. The two factors are
\[
 P=\begin{pmatrix}0&0&1&0\\0&0&k&1\\1&0&0&0\\0&1&0&0\end{pmatrix},
 \qquad Q=\begin{pmatrix}0&1&0&k\\0&0&1&1\\0&0&0&i\\1&0&0&0\end{pmatrix}.
\]
Indeed, $PQe_4=P(e_1k+e_2+e_3i)=e_3k+e_4+e_1i+e_2j$. If we used $i^{-1}j=-k$ instead, this column would have second entry $-j$. A test over a commutative field would miss this error.

\medskip\noindent\textbf{From vertices to matrices.}
Set $a=(1+i)/2$. Reading the colors from Case 10 and applying Lemma~\ref{color} gives
\[
\begin{aligned}
 X&=\diag(1,1,0,0),&
 Y&=\begin{pmatrix}0&0&1&0\\0&0&k&1\\-1&0&0&0\\0&-1&0&0\end{pmatrix},\\[6pt]
 Z&=\diag(1,i,1,0),&
 W&=\begin{pmatrix}0&a&0&k\\0&0&-a&-i\\0&0&0&i\\-1&0&0&0\end{pmatrix}.
\end{aligned}
\]
The entries $(1,2)$ and $(2,3)$ in the second commutator use opposite sides of the inverse. They give $a(1-i)=1$ and $(i-1)(-a)=1$. In position $(2,4)$ one obtains $i(-i)=1$. Thus
\[
 [X,Y][Z,W]=PQ=
 \begin{pmatrix}0&0&0&i\\1&0&0&j\\0&1&0&k\\0&0&1&1\end{pmatrix}.
\]

\medskip\noindent\textbf{A test of the noncentral color.}
In Case 11 the right tuple is $(1,0,i,1,0)$ and $q_{35}=k$. Hence $iw_{35}=k$ requires $w_{35}=-ik=j$. The reversed product $k(-i)=-j$ would give $-k$. This time the mistake would occur in the passage from a coloring to a commutator, even if both factors had already been constructed correctly.

\medskip\noindent\textbf{Scope.}
These calculations illustrate two distinct uses of multiplication order. The center of the rational quaternions is $\mathbb Q$. The argument for a center with two elements rests on Lemma~\ref{color}, which uses only centrality of $0$ and $1$ and invertibility of nonzero differences.

\newpage
\section{Illustrative examples in Python}\label{secpython}
\noindent\textbf{Role of the code.} The proof of Theorem~\ref{main} is complete at the end of Section~\ref{secassembly}. No step depends on a computer calculation, an exhaustive search or a test result. The script lets readers inspect the matrices and colorings in individual examples.

\medskip
The complete source of \texttt{bgt\_examples.py} appears in \hyperref[source]{Appendix A (p.~\pageref*{source})}. Run \texttt{python bgt\_examples.py} with Python 3.9 or later. Only the standard library is needed. The option \texttt{--case 10} prints the seven matrices $A,P,Q,X,Y,Z,W$ of the preceding section. For a new input, append a pair $(b,d)$ to \texttt{CASES}, using \texttt{None} for an absent scalar block and \texttt{O} for a zero scalar block.

\medskip\noindent\textbf{Coloring.}
The routine below uses zero-based indices. At each step it deletes a vertex of minimum remaining degree, breaking ties by index. Reversing the order makes at most two colors unavailable. The integers $0,1,2$ encode $0,1,i$. This deterministic choice can give different valid colors from the hand colorings in Figures 1 and 2.
\lstset{basicstyle=\small\ttfamily,columns=fullflexible,keepspaces=true,frame=single,rulecolor=\color{ink!40},xleftmargin=5pt,xrightmargin=5pt,framesep=5pt}
\begin{lstlisting}
def color(G):
    live = set(range(len(G)))
    order = []
    while live:
        v = min(live,key=lambda u:(len(G[u] & live),u))
        check(len(G[v] & live)<=2,'degree bound')
        live.remove(v)
        order.append(v)
    h = [-1]*len(G)
    for v in reversed(order):
        used = {h[u] for u in G[v]}
        h[v] = next(c for c in range(3) if c not in used)
    return h

def entry(a,b,x):
    if a == b:
        check(x==O,'same color')
        return O
    u = inv(add(a,neg(b)))
    return mul(u,x) if b in (O,U) else mul(x,u)
\end{lstlisting}
Here \texttt{O,U} denote zero and one. The tuple operations implement exact quaternion arithmetic. For each input the script checks both diagonals, every edge, $PQ=A$, the two commutators individually, and their product.

\begin{center}
\begin{tabular}{lr}
\hline
Input grid & Checks\\ \hline
$4\le m\le9$, $b_1=1$, other $b_r\in\{0,1\}$ & 504\\
$3\le m\le7$, all $b_r,d\in\{0,1\}$ with scalar block & 496\\
$m=4$, $b_r\in\{1,i,j,k\}$ independently & 256\\ \hline
Total & 1,256\\ \hline
\end{tabular}
\end{center}
All three grids passed. The binary entries here lie in characteristic zero. The program also rejects the reversed correction in Case 10. These tests cover the two explicit block constructions and do not implement a change of basis for arbitrary input matrices.

\newpage
\section{AI Declaration}\label{ai}
\noindent\textbf{GPT-6.3 Astra Middle (Multi-round conversations).}

\medskip
\noindent I proposed a graph-theoretic approach to Question 4.6, inspired by the work of Vsevolod Gubarev \cite{Gubarev} and Said N. Sidki \cite{Sidki}. I cite both papers solely as sources of inspiration. The factorization and three-coloring argument presented here use neither construction.

I used AI assistance over multiple rounds to develop the exposition, prepare the English manuscript and its \LaTeX{} source, draw the TikZ figures, develop the Lean formalization, and write and run the Python examples. The Python code serves only to illustrate the constructions. The proof is independent of all program output.

\bigskip
\noindent EntropyOutOfEntropy\par
\noindent\href{mailto:maradona20200204@gmail.com}{\texttt{maradona20200204@gmail.com}}

\clearpage
\appendix
\section{Complete source of \texttt{bgt\_examples.py}}
\label{source}
\noindent\textbf{\color{ink}For illustration only.}
The sole purpose of \texttt{bgt\_examples.py} is to generate and display examples of the constructions in this paper. Its checks apply only to the examples it generates. The proof of Theorem~\ref{main} is complete in Section~\ref{secassembly} and uses no computer calculations.

\smallskip\noindent Save the listing without line numbers and run it with Python 3.9 or later as described in Section~\ref{secpython}.
\lstset{language=Python,basicstyle=\fontsize{8.6}{10.1}\selectfont\ttfamily,
keywordstyle=\bfseries\color{ink},stringstyle=\color{greent},commentstyle=\color{ink},
numbers=left,numberstyle=\scriptsize\color{ink!70},numbersep=10pt,
numberblanklines=true,xleftmargin=22pt,xrightmargin=0pt,frame=none,
showstringspaces=false,upquote=false,keepspaces=true,columns=fullflexible}
\begin{lstlisting}
"""This script is used solely to generate and display examples.
The checks concern individual examples only. No computation in this file
is used to prove Theorem A or any lemma in the paper.

Python 3.9+. Run python bgt_examples.py to list the examples.
Run python bgt_examples.py --case 10 to display all matrices for Case 10.
Edit CASES to try other coefficients. Each quaternion is a tuple
(real, i, j, k) of integers or Fractions.
"""
from fractions import Fraction as F
from functools import lru_cache
from itertools import product
import argparse

def q(a=0,b=0,c=0,d=0):
    return (a,b,c,d)

O,U,I,J,K = q(),q(1),q(0,1),q(0,0,1),q(0,0,0,1)
labels = (O,U,I)

@lru_cache(4096)
def add(x,y):
    return tuple(a+b for a,b in zip(x,y))

def neg(x):
    return tuple(-a for a in x)

@lru_cache(4096)
def mul(x,y):
    a,b,c,d = x
    e,f,g,h = y
    return (a*e-b*f-c*g-d*h, a*f+b*e+c*h-d*g,
            a*g-b*h+c*e+d*f, a*h+b*g-c*f+d*e)

def inv(x):
    norm = sum(a*a for a in x)
    return tuple(F(a,norm) for a in (x[0],)+neg(x[1:]))

def blank(n):
    return [[O]*n for _ in range(n)]

def mm(A,B):
    C = blank(len(A))
    for r,row in enumerate(A):
        for k,a in enumerate(row):
            if a != O:
                for s,b in enumerate(B[k]):
                    if b != O:
                        C[r][s] = add(C[r][s],mul(a,b))
    return C

def comm(H,L):
    A,B = mm(H,L),mm(L,H)
    return [[add(a,neg(b)) for a,b in zip(x,y)] for x,y in zip(A,B)]

def check(ok,msg):
    if not ok:
        raise AssertionError(msg)

def factors(b,d=None):
    m = len(b)
    n = m + int(d is not None)
    A,P,Q = [blank(n) for _ in range(3)]
    for r in range(m):
        A[r][m-1] = b[r]
    for r in range(m-1):
        A[r+1][r] = U
    for r in range(m-2):
        P[r+2][r] = U
        Q[r][r+1] = U
        Q[r][m-1] = b[r+2]
    P[0][m-2] = P[1][-1] = Q[-1][0] = U
    Q[m-2][m-1] = b[0]
    if d is None:
        check(m>=4 and b[0]!=O,'need m>=4 and nonzero b1')
        P[1][m-2] = mul(b[1],inv(b[0]))
    else:
        check(m>=3,'need m>=3')
        A[m][m] = Q[m-1][m] = d
        P[m][m-1] = U
        Q[m][m-1] = b[1]
    return A,P,Q

def graph(M):
    return [{j for j,x in enumerate(row) if x!=O or M[j][i]!=O}
            for i,row in enumerate(M)]

def color(G):
    live = set(range(len(G)))
    order = []
    while live:
        v = min(live,key=lambda u:(len(G[u] & live),u))
        check(len(G[v] & live)<=2,'degree bound')
        live.remove(v)
        order.append(v)
    h = [-1]*len(G)
    for v in reversed(order):
        used = {h[u] for u in G[v]}
        h[v] = next(c for c in range(3) if c not in used)
    return h

def entry(a,b,x):
    if a == b:
        check(x==O,'same color')
        return O
    u = inv(add(a,neg(b)))
    return mul(u,x) if b in (O,U) else mul(x,u)

def lift(M):
    G = graph(M)
    h = color(G)
    H,L = blank(len(M)),blank(len(M))
    for r,row in enumerate(M):
        check(row[r]==O,'diagonal')
        H[r][r] = labels[h[r]]
        for s in G[r]:
            check(h[r]!=h[s],'edge')
            L[r][s] = entry(labels[h[r]],labels[h[s]],row[s])
    check(comm(H,L)==M,'commutator')
    return h,H,L

def verify(b,d=None):
    A,P,Q = factors(b,d)
    check(mm(P,Q)==A,'factorization')
    p,X,Y = lift(P)
    r,Z,W = lift(Q)
    check(mm(comm(X,Y),comm(Z,W))==A,'final product')
    return p,r,dict(A=A,P=P,Q=Q,X=X,Y=Y,Z=Z,W=W)

CASES = [
    ([U]*4,None), ([U,O,O,O],None), ([q(2),q(-3),O,U,q(4)],None),
    ([U]*7,None), ([U]*8,None), ([U]*9,None),
    ([U]*3,U), ([O,U,O],O), ([U,O,U,O,U],q(-1)),
    ([I,J,K,U],None), ([q(1,1),J,I,O,K],None), ([J,K,I],q(1,0,1))
]

def fmt(x):
    s = ''
    for a,t in zip(x,('','i','j','k')):
        if a:
            s += ('-' if a<0 else '+' if s else '')
            s += ('' if t and abs(a)==1 else str(abs(a)))+t
    return s or '0'

def colors(h):
    return ''.join('01t'[c] for c in h)

def suite():
    count = 0
    for m in range(4,10):
        for tail in product((O,U),repeat=m-1):
            verify((U,)+tail)
            count += 1
    print('Binary companion checks:',count)
    count = 0
    for m in range(3,8):
        for x in product((O,U),repeat=m+1):
            verify(x[:-1],x[-1])
            count += 1
    print('Binary mixed checks:',count)
    for b in product((U,I,J,K),repeat=4):
        verify(b)
    print('Quaternion grid checks:',4**4)
    A,P,Q = factors(CASES[9][0])
    P[1][2] = mul(inv(I),J)
    check(mm(P,Q)[1][3]==neg(J) and mm(P,Q)!=A,'negative control')
    print('Reversed inverse rejected. All checks passed.')

if __name__ == '__main__':
    parser = argparse.ArgumentParser(description=__doc__)
    parser.add_argument('--case',type=int,choices=range(1,len(CASES)+1))
    args = parser.parse_args()
    for idx,(b,d) in enumerate(CASES,1):
        if args.case and args.case!=idx:
            continue
        p,r,matrices = verify(b,d)
        print(idx, 'b='+','.join(map(fmt,b)), 'd='+('-' if d is None else fmt(d)),
              'P='+colors(p), 'Q='+colors(r), 'OK')
        if args.case:
            for name,M in matrices.items():
                print(name)
                for row in M:
                    print(' '.join(fmt(x).rjust(10) for x in row))
    if not args.case:
        suite()
\end{lstlisting}
\end{document}